\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{indentfirst}
\usepackage{xcolor}
\numberwithin{equation}{section}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue}
\usepackage{enumitem}
\setlist{nosep}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Lef}{\mathcal L}
\newcommand{\E}{\mathbb E}
\newcommand{\IH}{\operatorname{IH}}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ch}{\operatorname{ch}}

\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\sltoo}{\mathfrak{sl}_2}
\title{Lefschetz coefficients of quantum theta functions}
\author{Qiyue Tang}
\date{}
\begin{document}
\maketitle
\begingroup\renewcommand\thefootnote{}\endgroup
\begin{abstract}
We prove that the coefficients of quantum theta functions in the
skew-symmetric setting are characters of finite-dimensional
$\mathfrak{sl}_2$ representations. This proves Conjectures 1.4, 2.17 and
3.13 of Davison--Mandel and the two-wall conjecture stated as
Conjecture 3.12 in Davison's ICM 2026 survey.
\end{abstract}

\begingroup
\color{blue}
\section*{AI use and scholarly credit}
The results and original proof arguments of this paper were generated
using GPT-6-Pro in conversational mode. Codex was used
to review the arguments and refine the exposition. Rethlas-OSV,
combining Rethlas \cite{Rethlas} with OSVerify \cite{OSVerify}, was
also used to review the arguments.

By posting this manuscript on this platform, I do not seek to assert
ownership of the results or claim priority. I welcome anyone interested
in preparing a finished account or checking the arguments; the eventual
scholarly credit should go to those who undertake that work.
\par
\endgroup

\section{Introduction}
Fomin and Zelevinsky introduced cluster algebras in connection with
total positivity and canonical bases \cite{FZ}. A seed specifies a set of
algebraically independent cluster variables and exchange data; mutation
replaces one variable by a rational expression prescribed by those data.
The Laurent phenomenon puts every cluster variable in the Laurent ring
of every seed. A cluster monomial is a product of variables from one
cluster with nonnegative integer exponents. The basis problem asks for
distinguished elements extending these monomials and compatible with all
seed expansions. Positivity of an individual expansion and positivity
of multiplication in such a basis are separate requirements.

Fock and Goncharov placed this problem in the geometry of cluster
ensembles \cite{FG}. The associated $\mathcal A$- and $\mathcal X$-spaces
are assembled from algebraic tori by mutation maps. Their duality
conjectures relate regular functions on one space to integral tropical
points of a dual space. In seed coordinates, these tropical points are
integer vectors, and mutation changes their coordinates by piecewise
linear maps. This gives a candidate indexing set independent of a
single cluster. It also connects positive functions with the geometry
of the tropical space.

Theta functions arose geometrically in the mirror construction of
Gross, Hacking and Keel for log Calabi--Yau surfaces \cite{GHK}. The
input there is a surface with an anticanonical boundary cycle. Curve
counts determine corrections to the gluing of local models of its
mirror, and the mirror algebra is equipped with distinguished functions.
Scattering diagrams organize these corrections: a wall carries an
automorphism, and consistency requires that their ordered product around
a closed path be the identity. A broken line carries a monomial along
a piecewise linear path and changes it by a term of the wall
automorphism at each bend. Summing its terminal monomials constructs a
theta function. The endpoint determines the chart in which the function
is expressed, while its initial integral direction determines its index.

Gross, Hacking, Keel and Kontsevich applied this construction to cluster
varieties \cite{GHKK}. Their formal theta functions are indexed by
integral tropical points and include the cluster monomials. Broken-line
counts give positive expansions and multiplication coefficients.
Regularity requires a further distinction. The theta functions with
finite expansions define the middle algebra; the upper cluster algebra
is the intersection of the Laurent rings of the seed tori. Theorem 0.3
of \cite{GHKK} gives the canonical map from the middle algebra to the
upper algebra, injective for principal-coefficient $\mathcal A$-spaces
and for $\mathcal X$-spaces, and under the stated cone condition for
$\mathcal A$-spaces. Its image contains the algebra generated by global
monomials. The convexity results of their Section 8 give hypotheses for
full canonical-basis statements. Thus the formal construction, the
middle algebra, and identification with all regular functions have
distinct roles in the theory.

Berenstein and Zelevinsky introduced quantum cluster algebras using
compatible skew forms and quantum seeds \cite{BZ}. Their seed tori
have noncommuting monomials, so the coefficients of a quantum basis
retain a Laurent parameter. Mandel developed quantum theta functions
and their relation to refined tropical curve counts \cite{Mandel}.
Davison and Mandel established strong positivity for the resulting
theta bases in the skew-symmetric setting \cite{DMTheta}. Their
construction extends quantum cluster monomials, specializes to the
classical theta functions, and has nonnegative Laurent multiplication
coefficients. They also prove bar-invariance. The scattering atlas is
the collection of charts obtained from generic endpoints in the scattering
diagram. An element whose expansion in every such chart has nonnegative
Laurent polynomial coefficients has a theta expansion with nonnegative
Laurent polynomial coefficients, as shown by the coefficient-extraction
argument in the proof of \cite[Theorem 3.16]{DMTheta}.

The Lefschetz property refines positivity and bar-invariance. For an
integer $r\geq1$, put
\[
[r]_t=t^{r-1}+t^{r-3}+\cdots+t^{1-r},
\]
\[
\Lef=\left\{\sum_{r\geq1}m_r[r]_t:
m_r\in\mathbb N,\ m_r=0\text{ for all but finitely many }r\right\},
\]
where $t$ is the quantum parameter and $\mathbb N=\{0,1,2,\ldots\}$.
These are exactly the weight characters of finite-dimensional
$\mathfrak{sl}_2$ representations, where $\mathfrak{sl}_2$ is the
Lie algebra of traceless $2\times2$ matrices. For example, $t^2+1+t^{-2}$ belongs
to $\Lef$, whereas the nonnegative symmetric polynomial $t^2+t^{-2}$
does not. Davison's cohomological approach proves a Lefschetz refinement
for quantum cluster variables \cite{DavisonPos}. Davison--Mandel's
Theorem 1.5 establishes the theta-function assertion for acyclic seeds.
Their Conjecture 1.4 asks for it for every theta index and every generic
scattering chart.

We prove this assertion. More generally, scattering diagrams with
incoming labels in $\Lef$ admit completions with labels in $\Lef$, and
every coefficient in every broken-line expansion belongs to $\Lef$.
These statements prove Conjectures 2.17 and 3.13 of \cite{DMTheta},
respectively, and imply Conjecture 1.4. The two-wall factorization at the
end of their Section 7.3 is also the conjecture stated in signed
Donaldson--Thomas notation in Davison's ICM 2026 survey
\cite[Conjecture 3.12]{DavisonICM}.
Corollary~\ref{cor:icm} gives the parameter and order comparison.

The issue is already visible at a single joint of a scattering diagram.
For unit incoming labels, acyclic quiver moduli provide the required
Lefschetz operators. Arbitrary quantum-integer labels require a construction
compatible with both input gradings. We retain independent colors on each
incoming wall and identify every coefficient in the two Schur bases with
a multiplicity space in the intersection cohomology of a projective thin
bipartite quiver moduli space. Here ``thin'' means that every vertex space
has dimension one. A finite-group-invariant ample class then supplies the
Lefschetz operator on each multiplicity space.

The geometric comparison adds an independent loop and an invariant full
flag on each of the two sides. The resulting proper smooth family over
ordered spectra compares vertex permutations on thin moduli with block
Springer actions on colored moduli, using the sign-support result of
\cite{FYZ}. The identification of zero-potential BPS cohomology with
intersection cohomology comes from \cite{MR,DMCoHA}.
The one-sided source-color construction
in \cite{Tang} is a precursor of this comparison. The present proof uses
both sides and recovers the primitive BPS representations from the relative
cohomological Poincar\'e--Birkhoff--Witt (PBW) theorem of Davison and
Meinhardt \cite{DMCoHA}. Its
Euler-form exchange sign is canceled by the two permutation signs. Super
Schur evaluation subsequently allows arbitrary Lefschetz input characters,
including direct sums of both parities.

The universal formula is Theorem~\ref{thm:main}; its proof occupies
Sections~\ref{sec:colors}--\ref{sec:lefschetz}.
Theorems~\ref{thm:scattering} and~\ref{thm:theta} give the scattering and
theta assertions, and Corollary~\ref{cor:icm} identifies the ICM formulation.
Section~\ref{sec:acyclic} extends the color formula to arbitrary finite
acyclic quivers at a slope on which the Euler form is symmetric.

\section{The universal two-wall formula}\label{sec:universal}
We use the cone $\Lef$ defined in the introduction. Let $W_r$ be the
irreducible $r$-dimensional $\sltoo$ representation, graded by the
eigenvalues $r-1,r-3,\ldots,1-r$ of its Cartan element.
Quiver representations and varieties are over $\C$. Cohomology and
finite-group representations have rational coefficients; extension of
scalars to $\C$ is understood in the color evaluations below. Throughout, $\IH^j(N)$ denotes \emph{unshifted} intersection cohomology.
Thus a class in $\IH^j(N)$ has degree $j-D$ in $\IH(N)[D]$.
For a graded space $V$ we use $\chi_t(V)=\sum_j\dim(V^j)t^j$,
the ordinary dimension character.
More generally, $(V[D])^j=V^{j+D}$ defines the shift of a graded space.

For an alphabet $U=(u_1,u_2,\ldots)$, let $\Lambda(U)$ be the ring of
symmetric functions over $\Q$, with $p_m(U)=\sum_i u_i^m$ the power sums.
For $a\geq0$, let $S_a$ be the symmetric group on $a$ letters,
with $S_0$ trivial. A partition $\lambda\vdash a$ is a weakly decreasing
sequence of positive integers with sum $a$, with the empty sequence
allowed for $a=0$; $S^\lambda$ denotes the corresponding rational irreducible
representation of $S_a$, and $s_\lambda$ its Schur function.
The transpose partition is denoted $\lambda'$, and $\ell(\lambda)$ is the number of its parts. In a finite
alphabet with fewer than $\ell(\lambda)$ variables, $s_\lambda$ is zero.
The symbol $\boxtimes$ denotes the external tensor product of representations
of different groups, and $\sgn_a$ the one-dimensional sign representation
of $S_a$. We write $R^G$ for the subspace fixed by a group $G$ acting on $R$.
For a graded representation $R$ of $S_a\times S_b$, the space
$\Hom_{S_a\times S_b}(S^\lambda\boxtimes S^\mu,R)$ is graded by the target
degree and records the multiplicity of that irreducible representation.

Fix an integer $k\geq1$. The quantum torus has a basis $Z^{a,b}$ indexed by
$(a,b)\in\mathbb Z^2$ and multiplication
\[
Z^{a,b}Z^{c,d}=t^{k(ad-bc)}Z^{a+c,b+d}.
\]
Write $X=Z^{1,0}$ and $Y=Z^{0,1}$. We use its formal power-series
completion in nonnegative $(a,b)$, with coefficients in
$\Q(t)\otimes\Lambda(U)\otimes\Lambda(V)$; identities are interpreted at
each finite total degree $a+b$.
For integers $m,j\geq1$, the coefficient ring carries the algebra endomorphisms
\[
\psi_m(t)=(-1)^{m+1}t^m,\qquad
\psi_m(p_j(U))=p_{mj}(U),\qquad
\psi_m(p_j(V))=p_{mj}(V).
\]
These are the Adams operations; the two alphabets initially have even
variables, meaning parity zero. For $d=(d_1,d_2)\in\mathbb N^2\setminus\{0\}$,
write $Z^d=Z^{d_1,d_2}$. For a coefficient $P$ in the stated ring,
the Davison--Mandel dilogarithm on this ray is
\begin{equation}
\E(-PZ^d)=
\exp\!\left(\sum_{m\geq1}
 \frac{(-1)^{m+1}\psi_m(P)}{m(t^m-t^{-m})}Z^{md}\right).
\label{eq:1.1}
\end{equation}
The sign in the argument is additive: $\E(PZ^d)$ is the inverse of
$\E(-PZ^d)$. This convention has first coefficient
$P/(t-t^{-1})$ in $\E(-PZ^d)$.

Define $P_{a,b;k}(t;U,V)$ by the unique ordered factorization
\begin{equation}
\E(-p_1(U)X)\E(-p_1(V)Y)
=\E(-p_1(V)Y)
 \prod_{\substack{a,b>0\\ b/a\ \mathrm{decreasing}}}
 \E(-P_{a,b;k}(t;U,V)Z^{a,b})
 \E(-p_1(U)X).
\label{eq:1.2}
\end{equation}
All multiples on a ray are included. Factors on the same ray commute;
equivalently one may combine them into one plethystic ray factor.
At every finite positive-degree cutoff this is a finite problem. A
triangular recursion determines the factors: at total degree $a+b$ the
unknown $P_{a,b;k}$ occurs linearly as $P_{a,b;k}/(t-t^{-1})$.
Every other contribution comes from previously determined lower degrees,
including the higher Adams terms of smaller multiples on the same ray.
Subtracting those terms determines $P_{a,b;k}$ uniquely. Color degrees
are preserved at each step, so the coefficients lie in
$\Q(t)\otimes\Lambda(U)\otimes\Lambda(V)$, homogeneous of bidegree $(a,b)$.

A quiver representation assigns a finite-dimensional vector space to
each vertex and a linear map to each arrow. A subrepresentation is a
collection of vertex subspaces preserved by all arrow maps. Its
dimension vector records their dimensions. For a vertex weight
$\theta=(\theta_i)$, its weight is $\sum_i\theta_i d_i$ on a
subrepresentation of dimension vector $d$. We use the nonpositive
subobject convention below; this corresponds to the weight $-\theta$
in \cite[Definition 1.1]{King}.

\begin{theorem}\label{thm:main}
For $a,b\geq1$, let $N_{a,b;k}$ be the projective coarse moduli space of semistable
representations of the quiver with $a$ source vertices, $b$ sink vertices,
and $k$ arrows from every source to every sink. Every vertex has dimension
one, and the stability has weight $b$ at each source and $-a$ at each sink.
A representation is semistable if every subrepresentation has nonpositive
weight, and stable if every nonzero proper subrepresentation has negative
weight. The coarse moduli identifies semistable representations with the
same polystable associated graded.
Let
\[
G_{a,b}=S_a\times S_b,\qquad D_{a,b}=kab-a-b+1,
\]
and use ordinary geometric vertex permutation on intersection
cohomology. Then
\begin{equation}
P_{a,b;k}(t;U,V)=
 \sum_{\lambda\vdash a,\ \mu\vdash b}
 C_{\lambda,\mu;k}(t)s_\lambda(U)s_\mu(V),
\label{eq:1.3}
\end{equation}
where
\begin{equation}
C_{\lambda,\mu;k}(t)
=\chi_t\Hom_{G_{a,b}}\!
 \left(S^\lambda\boxtimes S^\mu,\,
  (\sgn_a\boxtimes\sgn_b)\otimes
  \IH(N_{a,b;k})[D_{a,b}]\right).
\label{eq:1.4}
\end{equation}
In particular, every $C_{\lambda,\mu;k}$ belongs to $\Lef$.
\end{theorem}

The stable locus in this moduli space is nonempty. Indeed, choose every
arrow nonzero. A subrepresentation containing a source must contain all
sinks; its weight is strictly negative unless it is the full
representation. A nonzero subrepresentation containing no source also has
negative weight. Irreducibility of the representation space implies that
the stable open subset is dense. The representation space has dimension $kab$. On the stable locus its
effective gauge torus has dimension $a+b-1$, giving dimension $D_{a,b}$.
For an acyclic quiver the affine invariant ring consists of constants,
so relative GIT projectivity gives a projective coarse moduli space.
The locus of nonzero arrows is a torus modulo the effective gauge torus;
its image is dense, giving the toric structure.

For $a=b=1$, the moduli is $\mathbb P^{k-1}$, so the formula gives
$P_{1,1;k}=[k]_t p_1(U)p_1(V)$. The proof of the general formula will be
completed in Section~\ref{sec:lefschetz}.

\section{Finite colors and BPS cohomology}\label{sec:colors}
For integers $r,s\geq1$, choose finite even alphabets
$U=(u_1,\ldots,u_r)$ and
$V=(v_1,\ldots,v_s)$. Let $Q_{r,s;k}$ be the corresponding complete
bipartite quiver. For dimension compositions
$\alpha\in\mathbb N^r$, $\beta\in\mathbb N^s$, set
\begin{equation}
P=|\alpha|=\sum_i\alpha_i,\quad Q=|\beta|=\sum_j\beta_j,\qquad
\delta_{\alpha,\beta}=kPQ-\sum_i\alpha_i^2-\sum_j\beta_j^2.
\label{eq:2.1}
\end{equation}
For fixed totals $P,Q>0$, put weight $Q$ on each source and $-P$ on
each sink. This is the stability of projected slope $Q/P$, with the same
subrepresentation convention as above. Write $u^\alpha=\prod_i u_i^{\alpha_i}$
and $v^\beta=\prod_j v_j^{\beta_j}$, with an empty product equal to one.
For dimension vectors $d,e$ of a quiver the Euler form is
$\chi(d,e)=\sum_v d_v e_v-\sum_{v\to w}d_v e_w$, counting every arrow.
A slope is called $\mu$-generic when this form is symmetric on all dimension
vectors of that slope.
For projected dimensions $(P,Q)$ and $(P',Q')$, the antisymmetric
Euler form is $k(P'Q-PQ')$. It vanishes when $Q/P=Q'/P'$, proving
$\mu$-genericity on every positive finite slope.

For a variety $X$ with an algebraic group $G$ acting on it, $[X/G]$
denotes the quotient stack, and $H^*([X/G],\Q)$ denotes equivariant
cohomology. The group of changes of bases at the colored vertices is
$\prod_i\GL_{\alpha_i}\times\prod_j\GL_{\beta_j}$, with
$\GL_0$ the trivial group. Its quotient of the semistable open subset
is denoted by $\mathfrak S_{\alpha,\beta}$. Put
\begin{equation}
H_{\alpha,\beta}
=H^*(\mathfrak S_{\alpha,\beta},\Q)[\delta_{\alpha,\beta}].
\label{eq:2.2}
\end{equation}
This is the ordinary-cohomology presentation of the dual compactly
supported virtual character used in DT integration. In particular, for
one isolated one-dimensional vertex it is
\begin{equation}
T=H^*(B\C^*)[-1],\qquad
\chi_t(T)=\frac{t}{1-t^2};
\label{eq:2.3}
\end{equation}
Here $B\C^*$ is the classifying stack of scalar automorphisms;
$H^*(B\C^*)=\Q[c]$ with $c$ in degree two. In $T$, the vector $c^m$ has
degree $2m+1$ for $m\geq0$, so $T$ is odd in every degree in which it is nonzero.
For zero potential the BPS object is normalized intersection cohomology
of the stable closure, or zero if the stable locus is empty
\cite[Theorem 4.6]{MR}, \cite[Theorem 4.10 and Corollary 4.11]{DMCoHA}. When the stable
locus is nonempty, the normalization is a shift by the coarse dimension
$\delta_{\alpha,\beta}+1$. Write its ordinary character as
$b_{\alpha,\beta}(t)$. We use ``BPS cohomology'' for this primitive object;
the cohomological integrality theorem reconstructs semistable stack
cohomology from its graded symmetric powers tensored with $T$.

The Harder--Narasimhan and integrality identities imply that the finite
alphabet evaluation of \eqref{eq:1.2} has
\begin{equation}
P_{P,Q;k}(t;U,V)=
\sum_{\substack{|\alpha|=P\\|\beta|=Q}}
 b_{\alpha,\beta}(t)u^\alpha v^\beta.
\label{eq:2.4}
\end{equation}
Here the collapse of degree lattices sends each source degree to $X$,
each sink degree to $Y$, retaining its color monomial. The antisymmetric
Euler form depends only on $(P,Q)$, so this map preserves the quantum
torus multiplication. It also respects the Adams operations on each ray.
Consequently the ordered product identity descends in every degree,
including all multiples on each output ray.

The Hall identity with positive arguments is
\begin{equation}
\E(p_1(V)Y)\E(p_1(U)X)
=\E(p_1(U)X)
 \prod_{b/a\ \mathrm{increasing}}
 \E(P_{a,b;k}Z^{a,b})\E(p_1(V)Y).
\label{eq:2.5}
\end{equation}
The full representation stack has character
\begin{equation}
\frac{t^{\sum_i\alpha_i^2+\sum_j\beta_j^2-kPQ}}
 {\prod_i\prod_{h=1}^{\alpha_i}(1-t^{2h})
  \prod_j\prod_{h=1}^{\beta_j}(1-t^{2h})}.
\label{eq:2.6}
\end{equation}
Indeed, for one vertex the dilogarithm expansion is
\[
\E(uX)=\sum_{n\geq0}
\frac{t^{n^2}}{\prod_{h=1}^n(1-t^{2h})}u^nX^n,
\]
with the empty denominator equal to one. For a commuting even variable
$z$, formula
\eqref{eq:1.1} gives
\[
\log\E(z)=\sum_{m\geq1}\frac{(-1)^{m+1}t^m z^m}{m(1-t^{2m})},
\qquad\E(z)=(1+tz)\E(t^2z).
\]
Writing $\E(z)=\sum_{n\geq0}a_nz^n$, comparison of coefficients gives
$a_0=1$ and $(1-t^{2n})a_n=t^{2n-1}a_{n-1}$ for $n\geq1$.
Iteration yields the displayed coefficient. Multiplying it over
all source and sink colors gives the two sums of squares in the numerator, and
the sink-before-source Weyl multiplication contributes $t^{-kPQ}$.
This gives the normalization in \eqref{eq:2.5}.
Inverting the whole identity gives \eqref{eq:1.2}, as in
\cite[\S7.3]{DMTheta}. 

For zero potential the monodromic vanishing-cycle normalization agrees
with the centered ordinary object; see \cite[Example 2.11]{DMCoHA}.
The purity and Tate assertions in
\cite[\S6.3.4, Propositions 6.21--6.22]{DMTheta} identify the DT weight
character with this $\chi_t$. Consequently \eqref{eq:2.4} is expressed in the
original DM parameter, with the indicated cohomological shifts.

It remains to identify \eqref{eq:2.4} with the Frobenius characteristic in \eqref{eq:1.3}.
The next two sections supply that identification.

\section{Double-loop Springer polarization of stacks}\label{sec:polarization}
We extend the source-color construction of \cite{Tang} to both sides.
The sheaf-theoretic input is the standard
Grothendieck--Springer sign-support statement, in the formulation
of \cite[\S3]{FYZ}. We use its Betti version: the Springer
correspondences and sign idempotents act on rational constructible
complexes, and the zero nilpotent fiber is the full complex flag variety.

\subsection{A proper smooth family over ordered spectra}
Fix $P,Q>0$, and an integer $f\geq1$. On vector spaces
$U_0=\C^P$, $W_0=\C^Q$, consider two independent endomorphisms
$L_U,L_W$, $k$ arbitrary maps $U_0\to W_0$, and $f$ framing vectors in
$U_0$. Add a one-dimensional framing vertex, with $f$ arrows to $U_0$. Choose rational
$0<\epsilon<1$ and stability
\begin{equation}
\theta_U=Q-\epsilon/P,\qquad
\theta_W=-P,\qquad \theta_\infty=\epsilon.
\label{eq:3.1}
\end{equation}
The weight of a subrepresentation of dimensions $(A,B,\eta)$,
$\eta\in\{0,1\}$, is
\begin{equation}
QA-PB+\epsilon(\eta-A/P).
\label{eq:3.2}
\end{equation}
The integer $QA-PB$ must vanish if this expression is zero, since
$|\epsilon(\eta-A/P)|<1$. Then $\eta=A/P$. If $\eta=0$ this forces
$A=B=0$; if $\eta=1$ it forces $A=P$ and $B=Q$. Thus
semistability equals stability.

Let $M^f$ be the resulting stable GIT quotient. Fixing the framing basis
identifies the effective gauge group with $\GL_P\times\GL_Q$, and its
action is free: a stable object's endomorphisms are scalars, and fixing
the framing basis forces that scalar to be one. Let $F^f$ additionally record full flags in $U_0,W_0$
preserved by the corresponding loops. The flag map
$r:F^f\to M^f$ is projective. Concretely, construct $F^f$ as the closed
loop-invariant incidence scheme in the two relative full flag bundles
over the free reductive quotient $M^f$. The Borel presentation below describes this scheme.

Put
\[
\mathcal T=\mathbb A^P\times\mathbb A^Q,\qquad
\mathcal S=\Sym^P\mathbb A^1\times\Sym^Q\mathbb A^1,
\]
and let $\pi:\mathcal T\to\mathcal S$ be the finite quotient.
Here $\Sym^d\mathbb A^1=(\mathbb A^1)^d/S_d$ parametrizes unordered
multisets of $d$ complex numbers, including repeated values.
Reading the induced endomorphism on each one-dimensional flag quotient
defines $h:F^f\to\mathcal T$.

For a morphism $f$, $Rf_*$ denotes derived direct image of rational
constructible complexes, and $R^jf_*$ its degree-$j$ cohomology sheaf;
pullbacks in this argument are derived pullbacks.

\begin{lemma}\label{lem:smoothproper}
The map $h$ is proper and smooth, of relative dimension
\begin{equation}
fP+kPQ-P-Q.
\label{eq:3.3}
\end{equation}
Hence $E_f^j=R^jh_*\Q$ is a constant local system on $\mathcal T$.
\end{lemma}
\begin{proof}
The affine invariant quotient of all loop, arrow and framing data is
$\mathcal S$. One first uses the common scalar action on $U_0,W_0$ to
exclude framing variables from invariants, and then a relative scalar
action to exclude cross-arrow variables. The remaining invariants are
the two characteristic polynomials. Relative GIT projectivity
\cite[\S2]{King}, together with stable equals semistable, gives a
projective map $M^f\to\mathcal S$. Composing with $r$ gives a proper map.
Its lift $h$ through the separated finite morphism $\pi$ is proper:
its graph is closed in $F^f\times_{\mathcal S}\mathcal T$ and the second
projection is a base change of a proper map.

Let $B_d\subset\GL_d$ be the upper triangular subgroup and
$\mathfrak b_d$ its Lie algebra. A superscript $s$ on the representation
space denotes its stable open subset. Fixing standard full flags gives
\begin{equation}
F^f\simeq
\left[
 \left(\mathfrak b_P\oplus\mathfrak b_Q
 \oplus\Hom(U_0,W_0)^k\oplus U_0^f\right)^s
 /(B_P\times B_Q)\right].
\label{eq:3.4}
\end{equation}
Projection from the stable open set to the two diagonals is smooth.
The Borel action is free; smoothness descends along this smooth torsor.
Subtracting the Borel dimensions cancels the dimensions of the two
Borel Lie algebras, leaving total dimension $kPQ+fP$.
This gives \eqref{eq:3.3}. Proper smooth base change makes $E_f^j$ a local system,
which is constant because the complex affine space $\mathcal T$ is
simply connected.
\end{proof}

\subsection{The geometric permutation action}
Over the open set $\mathcal T_{\rm reg}$ of
distinct eigenvalues on each side, put $\mathcal S_{\rm reg}=\pi(\mathcal T_{\rm reg})$.
For distinct source eigenvalues $\lambda_1,\ldots,\lambda_P$, the
projector onto the $i$th eigenline is
$\prod_{j\ne i}(L_U-\lambda_j)/(\lambda_i-\lambda_j)$; the analogous
formula applies to $L_W$. These projectors decompose $U_0,W_0$ into
ordered eigenlines. Loop-invariant subspaces are precisely
sums of these eigenlines. Consequently
\begin{equation}
F^f|_{\mathcal T_{\rm reg}}
\simeq \mathcal T_{\rm reg}\times M_{\rm thin}^f,
\label{eq:3.5}
\end{equation}
where $M_{\rm thin}^f$ is the stable moduli of the thin bipartite
quiver with $P$ source and $Q$ sink vertices, a common one-dimensional
framing vertex, and $f$ arrows from it to each source. Each source has
weight $Q-\epsilon/P$, each sink weight $-P$, and the framing vertex
weight $\epsilon$.
Reordering the spectra corresponds exactly to relabeling its source and
sink vertices.

The product description over $\mathcal T_{\rm reg}$ gives its
geometric $S_P\times S_Q$-action. We also write $E_f^j$ for this constant system
viewed as its fiber when taking a group multiplicity. Together with the coordinate action on $\mathcal T$,
this defines an equivariant structure on the entire constant system.

We write
$\mathfrak{gl}_d=\operatorname{End}(\C^d)$. The notation
$\mathcal{IC}_X$ means the intersection complex normalized to restrict to
$\Q[\dim X]$ on the smooth locus of a pure-dimensional variety $X$.
Intermediate extension means the perverse extension having no subobject
or quotient supported on the complement of that locus.
The other construction of an action uses the Cartesian pullback of the
product of two Grothendieck resolutions along
\[
M^f\longrightarrow
[\mathfrak{gl}_P/\GL_P]\times[\mathfrak{gl}_Q/\GL_Q].
\]
It gives the Springer action on $Rr_*\Q$. These two constructions agree.
Indeed, if $c:M^f\to\mathcal S$ is the characteristic-polynomial map,
\begin{equation}
R^j(cr)_*\Q=\pi_*E_f^j.
\label{eq:3.6}
\end{equation}
The finite map $\pi$ is small, since all its fibers have dimension zero.
Since $E_f^j$ is constant on the smooth space $\mathcal T$, $\pi_*E_f^j[P+Q]$ is the intermediate extension of its
restriction to $\mathcal S_{\rm reg}$. Endomorphisms of this extension
are determined on that open set. There both actions are the same
reordering of flags and eigenlines, so they agree everywhere.
At a collision point, the action of its Young stabilizer is therefore
the corresponding block Springer action. This identifies the action with geometric vertex permutations.

\subsection{Block signs and the exact shift}
For compositions $\alpha,\beta$ choose a spectrum having the indicated
multiplicities within each side. Its Young stabilizer is
\[
G_{\alpha,\beta}=\prod_iS_{\alpha_i}\times\prod_jS_{\beta_j}.
\]
For $d\geq1$, let $\mathcal N_d$ be the nilpotent cone in
$\mathfrak{gl}_d$, and let $\rho_d$ be the map from pairs consisting of an
endomorphism and a preserved full flag to the endomorphism.
With the Grothendieck action for which the top cohomology of the zero
nilpotent flag fiber is sign, the Springer sign summand on the nilpotent
cone is
\begin{equation}
\Hom_{S_d}(\sgn_d,R\rho_{d,*}\Q)|_{\mathcal N_d}
=\Q_{\{0\}}[-d(d-1)].
\label{eq:3.7}
\end{equation}
The block action is the product action; these facts are precisely
\cite[Corollary 3.7 and proof of Proposition 3.8]{FYZ}.
Applying \eqref{eq:3.7} separately to every block on both sides selects the
locus where each block loop is scalar. That locus is the stable moduli $M_{\alpha,\beta}^f$ of the colored
quiver $Q_{r,s;k}$ with dimensions $\alpha,\beta$, a common
one-dimensional framing vertex, and $f$ arrows to each source color.
The weights are $Q-\epsilon/P$ on source colors, $-P$ on sink colors,
and $\epsilon$ at the framing vertex. Source and sink spectra vary
independently.

Set
\[
2g_{\alpha,\beta}
=\sum_i\alpha_i(\alpha_i-1)+\sum_j\beta_j(\beta_j-1).
\]
In the following projector, $\sgn$ is the restriction of
$\sgn_P\boxtimes\sgn_Q$ to $G_{\alpha,\beta}$.
Taking a finite-group sign summand is exact over $\Q$, hence commutes
with pullback. The Cartesian Grothendieck resolution and proper base
change therefore pull \eqref{eq:3.7} back to the scalar-block locus.
The product of its top flag lines gives
\begin{equation}
\Hom_{G_{\alpha,\beta}}
 (\sgn,E_f^j)
 \cong H^{j-2g_{\alpha,\beta}}(M_{\alpha,\beta}^f,\Q).
\label{eq:3.8}
\end{equation}
On this fixed ordered-spectrum locus with distinguished blocks, the
top flag cohomology line has trivial monodromy: the structure groups
are connected general linear groups and preserve the fundamental class.
The global permutation action is retained separately. Put $\delta_{\rm thin}=kPQ-P-Q$, and let
$H_{P,Q}^{\rm thin}$ be the cohomology of the thin semistable stack shifted
by $\delta_{\rm thin}$. The shift satisfies
\begin{equation}
\delta_{\rm thin}-\delta_{\alpha,\beta}=2g_{\alpha,\beta}.
\label{eq:3.9}
\end{equation}

\subsection{Framing and stabilization}
The map from $M_{\alpha,\beta}^f$ to $\mathfrak S_{\alpha,\beta}$
is the stable open subset of the rank-$fP$ framing bundle. Its complement
has codimension tending to infinity with $f$.
If the underlying representation is not semistable, a positive-weight
subrepresentation, taken with framing dimension zero, still has positive
perturbed weight: its original positive integer weight decreases by less
than one. For a semistable underlying representation, the only possible
destabilizing framed subobject has framing dimension one and original
weight zero. Thus bad framing lands in the source subspace of a proper
equal-slope subrepresentation. That source dimension $A$ satisfies $A<P$.
For fixed subspaces the codimension is $f(P-A)\geq f$; allowing the
subspaces to vary subtracts at most
$\sum_i A_i(\alpha_i-A_i)+\sum_j B_j(\beta_j-B_j)$, the dimension
of their product of Grassmannians. Here $A_i,B_j$ are the subdimensions
at the colored vertices.
Thus ordinary $H^j$ stabilizes for every fixed $j$.
More explicitly, allowing all vertex subspaces loses at most
\[
C_{\alpha,\beta}=\sum_i\lfloor\alpha_i^2/4\rfloor
+\sum_j\lfloor\beta_j^2/4\rfloor
\]
dimensions. The bad locus has codimension at least
$f-C_{\alpha,\beta}$, so the comparison is an isomorphism in
ordinary degrees $j<2(f-C_{\alpha,\beta})-1$.
Indeed, on smooth finite-dimensional equivariant approximations, local
cohomology supported on a closed subset of complex codimension $c$
vanishes below degree $2c$. The localization exact sequence gives this
range, which persists as the approximation dimension increases.

For each desired centered degree choose $f$ large enough for both
ordinary degrees in \eqref{eq:3.8} to lie in their stable ranges.
The thin framed-to-stack comparison is geometrically
$S_P\times S_Q$-equivariant. Thus we first stabilize ordinary
cohomology and only then shift by $\delta_{\rm thin}$ or
$\delta_{\alpha,\beta}$. The equality
$j-\delta_{\rm thin}=(j-2g_{\alpha,\beta})-\delta_{\alpha,\beta}$
from \eqref{eq:3.9} shows that the centered degrees match. We obtain
\begin{equation}
\chi_t H_{\alpha,\beta}
=\chi_t\!\left[
\left((\sgn_P\boxtimes\sgn_Q)\otimes H_{P,Q}^{\rm thin}\right)
 ^{G_{\alpha,\beta}}\right]
\label{eq:3.10}
\end{equation}
with geometric source/sink permutations on the right. The identity concerns each fixed ordered color
composition. It is this dimension identity that enters the primitive
comparison below.

\section{Permutation actions on BPS cohomology}\label{sec:pbw}
The stack comparison must now be passed to primitive BPS cohomology
while retaining the geometric permutation action.

Fix coprime integers $p,q>0$. For $n\geq1$, consider label sets
of sizes $(P,Q)=(np,nq)$. A PBW decomposition of a thin dimension vector partitions
the source labels and sink labels into disjoint supports. Every
nonzero factor on this slope has projected dimensions
$(P_i,Q_i)=n_i(p,q)$. There are no source-only or sink-only factors on
a positive finite slope.

Let $d_i$ be the thin dimension vector of support $i$. For two disjoint
supports, writing $\chi_{ij}=\chi(d_i,d_j)$, the Euler forms are
\[
\chi_{12}=-kP_1Q_2,\qquad
\chi_{ii}=P_i+Q_i-kP_iQ_i.
\]
The extra symmetry in the relative cohomological PBW theorem is
\begin{equation}
\tau(d_1,d_2)=\chi_{12}+\chi_{11}\chi_{22}\pmod2
\label{eq:4.1}
\end{equation}
in addition to ordinary cohomological Koszul symmetry
\cite[Theorem C, formula (15)]{DMCoHA}.
In the field $\mathbb F_2=\mathbb Z/2\mathbb Z$, substituting $P_i=n_ip$, $Q_i=n_iq$ gives
$\chi_{ii}=n_i(p+q+kpq)$, and hence
\[
\tau(d_1,d_2)=n_1n_2\bigl(kpq+(p+q+kpq)^2\bigr)
=n_1n_2(p+q).
\]
Consequently
\begin{equation}
\tau(d_1,d_2)
=n_1n_2(p+q)
=P_1P_2+Q_1Q_2\pmod2.
\label{eq:4.2}
\end{equation}
The block exchange in the restriction of
$\sgn_P\boxtimes\sgn_Q$ has exactly the last sign. Twisting the whole thin
symmetric sequence by this representation cancels the extra $\tau$,
while leaving the ordinary cohomological Koszul symmetry intact.

\subsection{Naturality and the relative PBW theorem}
\begin{lemma}\label{lem:pbw}
For the thin complete bipartite quivers at a fixed positive slope,
the relative PBW morphism is natural under all source and sink
relabelings. In projected degree $(P,Q)$, its primitive factor has the
geometric action on $\IH(N_{P,Q;k})[D_{P,Q}]$ and the trivial action on $T$.
\end{lemma}
\begin{proof}
All quivers on different finite label sets are related by relabeling;
restriction to a support gives the corresponding smaller complete
bipartite quiver. The moduli constructions, direct-sum morphisms,
perverse filtrations and Hall correspondences respect these maps.
The correspondence stacks and their complex algebraic push/pull maps
are preserved by relabeling, as are the Euler normalization and the
zero-potential constant/intersection complexes. The relative product uses the $\tau$ symmetry of \eqref{eq:4.1}.

For zero potential and a thin positive support, the stable open subset
is nonempty. The primitive term is the canonical strict-full-support
intersection-complex summand in the direct image of the stack
cohomology. On the stable open its multiplicity is $T$, the cohomology
of the scalar automorphism group. Vertex relabeling fixes the scalar
automorphism $\lambda\operatorname{id}$, so acts trivially on $T$.
The canonical full-support construction and its intermediate extension
therefore identify the action on the primitive with the geometric
action on $\IH(N_{P,Q;k})[D_{P,Q}]$.

For a thin support dimension vector $d$, let $\mathfrak S_d$ be its
semistable stack and $N_d$ its coarse moduli. The map
$p:\mathfrak S_d\to N_d$ sends a representation to the direct sum of
its stable Jordan--H\"older factors of the fixed slope. Over the stable open, each
$R^{2m}p_*\Q$ has its canonical rank-one fiber generated by $c^m$ in
$H^*(B\C^*)$; a band-preserving relabeling fixes this generator.
On the thin stack an invariant representative of the degree-two
fiber generator is
\[
\frac{1}{|\operatorname{supp}d|}
\sum_{v\in\operatorname{supp}d}c_1(\mathcal L_v),
\]
where $\operatorname{supp}d$ is the set of vertices of dimension one,
$\mathcal L_v$ is the tautological line at vertex $v$, and
$c_1$ denotes the first Chern class. Each summand restricts to the
generator $c$ on the scalar fiber. Base change for relabeling gives
coherent actions on $Rp_*\mathcal{IC}$ and its perverse cohomology.
The strict-full-support part consists of the simple perverse summands
whose support is the entire coarse moduli space. It is intrinsic, and
its restriction to the stable open determines it by intermediate
extension, giving the equivariant primitive inclusion.

Hall covariance has a direct description on thin supports. For a thin output dimension vector, the block supports are disjoint. For $0\to E_1\to E\to E_2\to0$, arrows from source support 1
to sink support 2 are zero; reverse cross arrows are arbitrary
extension coordinates. Thus the extension stack is an affine bundle
of rank $kP_2Q_1$ over the two block stacks and maps to the total
stack by a coordinate-zero embedding of codimension $kP_1Q_2$.
Relabeling preserves both maps. Smooth pullback,
Gysin/trace and direct image commute with these isomorphisms;
permuting complex coordinates preserves their complex orientation.
On the common slope $P_1Q_2=P_2Q_1$, and the shift for the union
minus the two block shifts is
\[
\begin{aligned}
&k(P_1+P_2)(Q_1+Q_2)-(P_1+P_2)-(Q_1+Q_2)\\
&\quad-(kP_1Q_1-P_1-Q_1)-(kP_2Q_2-P_2-Q_2)
=2kP_1Q_2.
\end{aligned}
\]
This equals the Gysin degree.
Hence the normalized multiplication is relabeling-equivariant.
An exchange of the ordered factors is a separate operation and uses
the prescribed $\tau$ braiding, already accounted for in \eqref{eq:4.2}.

Apply the relative canonical PBW theorem and push to dimension vectors. The natural identification with the perverse
associated graded of absolute cohomology
\cite[Proposition 5.7, Corollary 4.11, Theorem C]{DMCoHA}
suffices for the resulting graded group character. The finite group
preserves the filtration, hence a representation and its associated
graded have the same character in every cohomological degree. 
More explicitly, the morphism in \cite[Theorem 6.9]{DMCoHA} is the
composition of the canonical inclusion of Corollary 4.11, the
$\tau$-symmetric projector, and iterated relative Hall multiplication.
Each of these three maps is preserved by relabeling. The known
nonequivariant isomorphism is therefore an equivariant isomorphism.
\end{proof}

Let
\[
R_H(P,Q)=(\sgn_P\boxtimes\sgn_Q)\otimes H_{P,Q}^{\rm thin},
\quad
R_B(P,Q)=(\sgn_P\boxtimes\sgn_Q)\otimes
 \IH(N_{P,Q;k})[D_{P,Q}].
\]
At $(0,0)$ set $R_H(0,0)=\Q$ and $R_B(0,0)=0$; away from
the chosen positive slope set both sequences to zero.
A bivariate symmetric sequence assigns to each pair of finite label
sets a graded vector space, functorially under bijections; equivalently it
assigns an $S_P\times S_Q$ representation to each $(P,Q)$. Its induction
product is
\[
(R\star R')(P,Q)=\!\!\bigoplus_{\substack{P_1+P_2=P\\Q_1+Q_2=Q}}
\operatorname{Ind}_{(S_{P_1}\times S_{Q_1})\times(S_{P_2}\times S_{Q_2})}^{S_P\times S_Q}
\bigl(R(P_1,Q_1)\otimes R'(P_2,Q_2)\bigr).
\]
The groups in the subscript act on disjoint label blocks. We define
$\Sym_{\rm seq}(R)=\bigoplus_{m\geq0}(R^{\star m})^{S_m}$, where $S_m$
permutes factors with sign $(-1)^{ij}$ when degrees $i,j$ are exchanged.
The $m=0$ term is the unit at $(0,0)$. Brackets below record degreewise
characters, so extensions and their associated graded have the same class.
Lemma~\ref{lem:pbw} and the sign cancellation give
\begin{equation}
[R_H]=[\Sym_{\rm seq}(T\otimes R_B)].
\label{eq:4.3}
\end{equation}

\subsection{Shifts and tensor permutations}
There are three distinct sources of signs. A geometric automorphism of
one variety $N$ acts on its globally shifted $\IH(N)[\dim N]$ without
an additional sign character. Exchanging two already shifted tensor
factors, however, uses their cohomological Koszul sign. Finally, the
normalized Hall symmetry has the extra term $\tau$ in \eqref{eq:4.1}.
The degree-zero representation $\sgn_P\boxtimes\sgn_Q$ cancels only
this last term, leaving the Koszul symmetry and the odd grading of $T$.

This distinction is the issue discussed in
\cite[Proposition 3.5 and Remark 3.6]{MR}: a naive geometric permutation
of several factors and the sheaf-theoretic permutation of their shifted
intersection complexes can differ by a dimension sign. In
\cite[\S6.1]{DMCoHA}, moving the half-Tate normalization factors
explicitly produces the term $\chi_{11}\chi_{22}$ in $\tau$.

With sink dimension one, a
colored source of dimension $\alpha_i$ is stable precisely when its
$k$ outgoing linear forms define an injection $\C^{\alpha_i}\to\C^k$.
The coarse moduli is therefore $\prod_i\operatorname{Gr}(\alpha_i,k)$,
where $\Gr(m,k)$ parametrizes $m$-dimensional subspaces of $\C^k$,
empty when some $\alpha_i>k$. The centered Grassmannian character
is $\chi_t\Lambda^{\alpha_i}W_k$. To see the grading, the Schubert
cells of $\Gr(m,k)$ are indexed by $1\leq i_1<\cdots<i_m\leq k$
and have complex dimensions $\sum_j(i_j-j)$. After shifting by
$m(k-m)$ their cohomological degrees are
$2\sum_j i_j-m(k+1)$. These are the sums of the corresponding weights
$2i_j-k-1$ of $W_k$, which proves the character identity. For a vector space $W$ define the ordinary Schur functor by
$S_\lambda(W)=\Hom_{S_a}(S^\lambda,W^{\otimes a})$ for
$\lambda\vdash a$, with ordinary tensor permutations.
The ordinary dual Cauchy identity gives, for all $a$,
\[
P_{a,1;k}(t;U,V)
=p_1(V)\sum_{\lambda\vdash a}s_\lambda(U)
\chi_t S_{\lambda'}(W_k).
\]
Geometrically $N_{a,1;k}=(\mathbb P^{k-1})^a$ and its external action
uses geometric factor permutations; the global sign gives exactly
the transpose $\lambda'$. 

For example, $N_{2,1;2}=\mathbb P^1\times\mathbb P^1$.
Its geometric $S_2$ factor swap gives
\[
\IH(N_{2,1;2})[2]\cong\mathbf1\otimes W_3\ \oplus\ \sgn_2\otimes W_1,
\]
where $\mathbf1$ is the trivial $S_2$ representation. After the
source-sign twist this yields
$C_{(1,1),(1);2}=[3]_t$ and $C_{(2),(1);2}=1$.
The two-arrow Kronecker moduli of dimension $(2,1)$ is a point,
which also gives the latter coefficient.

\subsection{Evaluation on colors and induction}
For even vector spaces $A=\C^r,B=\C^s$, equipped with their diagonal
color tori of weights $u_i,v_j$, define the evaluation of a bivariate
symmetric sequence $R$ by
\begin{equation}
\operatorname{Ev}_{A,B}(R)
=\bigoplus_{P,Q\geq0}
 \left(R(P,Q)\otimes A^{\otimes P}\otimes B^{\otimes Q}\right)
 ^{S_P\times S_Q}.
\label{eq:4.4}
\end{equation}
In characteristic zero this is symmetric monoidal for the induction
product on sequences and ordinary graded tensor product.
For the monoidality assertion, apply Frobenius reciprocity to each
induced summand in $R\star R'$ and restrict
$A^{\otimes P}\otimes B^{\otimes Q}$ to its two label blocks.
The resulting invariants are the tensor product of the evaluations of
$R$ and $R'$. Block exchange gives the same graded permutation on both
sides. For a fixed color weight $(\alpha,\beta)$, the tensor basis is
the permutation module
$\operatorname{Ind}_{G_{\alpha,\beta}}^{S_P\times S_Q}\mathbf1$.
Frobenius reciprocity identifies its contribution with
$R(P,Q)^{G_{\alpha,\beta}}$.

Applying \eqref{eq:4.4} to \eqref{eq:4.3}, stack polarization \eqref{eq:3.10} identifies every
color-weight graded dimension on the left with that of the actual
colored semistable stack. 
Let $H_{\rm colored}$ be the sum of colored semistable stack cohomologies
on the fixed slope, with their virtual shifts and dimension gradings,
including the degree-zero unit. Let $B_{\rm colored}$ be the sum of their
positive-degree BPS objects. For a graded space $V$, write
$\Sym(V)=\bigoplus_{m\geq0}(V^{\otimes m})^{S_m}$, with Koszul
permutations and degree-zero term $\Q$. Ordinary character integrality gives
\begin{equation}
[H_{\rm colored}]=[\Sym(T\otimes B_{\rm colored})].
\label{eq:4.5}
\end{equation}
The equality of underlying
symmetric-object characters follows from \cite[Proposition 6.2]{DMCoHA}:
the extra Euler-form symmetry can be untwisted, and $\tau(d,d)=0$
preserves the symmetric or exterior power assigned to repeated identical
dimension labels.

Compare \eqref{eq:4.3}--\eqref{eq:4.5} inductively in $n$.
At total projected degree $(np,nq)$, the only unknown primitive term is
$T$ times the degree-$n$ BPS character; every product with two or more
factors uses smaller positive $n_i$ and is already identified.
Subtract these lower terms and cancel
$t/(1-t^2)$ in $\Q((t))$, the field of Laurent series bounded below
in $t$, separately at each dimension. Its inverse is $(1-t^2)/t$.
The induction starts at $n=1$, where there are no lower products.
This proves
\begin{equation}
b_{\alpha,\beta}(t)
=\chi_t R_B(P,Q)^{G_{\alpha,\beta}}.
\label{eq:4.6}
\end{equation}

Schur--Weyl decomposition gives
\[
\operatorname{Ev}_{A,B}(R_B)_{P,Q}
\cong\bigoplus_{\lambda\vdash P,\,\mu\vdash Q}
\Hom_{S_P\times S_Q}(S^\lambda\boxtimes S^\mu,R_B(P,Q))
\otimes S_\lambda(A)\otimes S_\mu(B).
\]
Taking the color-torus character, the last two factors contribute
$s_\lambda(U)s_\mu(V)$. Thus \eqref{eq:4.6} gives
\eqref{eq:1.3}--\eqref{eq:1.4} for every number of finite colors.
Compatibility on adding unused colors
makes this an identity of universal symmetric functions.

\section{Lefschetz operators and input specialization}\label{sec:lefschetz}
\subsection{The multiplicity spaces}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
The space $N_{a,b;k}$ is projective. Its intersection cohomology
satisfies Hard Lefschetz \cite{Karu}. Choose an ample line bundle $A$.
The first Chern class of $\bigotimes_{g\in G_{a,b}}g^*A$ is ample
and $G_{a,b}$-invariant, where $g^*A$ denotes pullback along the
vertex-permutation automorphism $g$.
Let $L$ be cup product with this class. Hard Lefschetz gives isomorphisms
$L^m:\IH^{D_{a,b}-m}(N_{a,b;k})\to\IH^{D_{a,b}+m}(N_{a,b;k})$ for $m\geq0$.
These maps commute with vertex permutations. Applying the exact functor
$\Hom_{G_{a,b}}(S^\lambda\boxtimes S^\mu,-)$ preserves the
isomorphisms, and the primitive decomposition gives the corresponding
finite-dimensional $\sltoo$ module.
The external sign twist does not change grading or this operator.
Equation \eqref{eq:1.4} thus proves $C_{\lambda,\mu;k}\in\Lef$.
\end{proof}

\subsection{Super Schur specialization}
\begin{lemma}\label{lem:super}
For $R\in\Lef$ and a partition $\lambda$, the specialization of
$s_\lambda$ defined by $p_m\mapsto\psi_m(R)$ belongs to $\Lef$.
\end{lemma}
\begin{proof}
Put $a=|\lambda|$, the sum of the parts of $\lambda$.
Let $R(t)\in\Lef$, choose an $\sltoo$ representation $V_R$ with character
$R$, and give its weight-$j$ subspace parity $j\bmod2$.
The raising and lowering operators change the weight by two, so the
$\sltoo$ action is even. Graded permutations of $V_R^{\otimes a}$
therefore commute with $\sltoo$.

Choose a homogeneous weight basis. A tensor basis vector contributes
to the trace of an $m$-cycle only when all its factors are the same
basis vector. For a degree-$j$ vector the cyclic permutation has sign
$(-1)^{(m-1)j}$ and total degree $mj$. Thus an $m$-cycle has
ordinary graded trace
\begin{equation}
\sum_j(-1)^{(m-1)j}\dim V_R^j\,t^{mj}
=\psi_m(R(t)).
\label{eq:5.1}
\end{equation}
For $\sigma\in S_a$, the graded trace on $V_R^{\otimes a}$ is the
product of \eqref{eq:5.1} over its disjoint cycles. Here the graded
trace means the sum of the ordinary traces on degree-$j$ subspaces,
weighted by $t^j$. Taking $S_a$-invariants in
$(S^\lambda)^*\otimes V_R^{\otimes a}$ uses the averaging projector
$a!^{-1}\sum_{\sigma\in S_a}\sigma$; its graded trace is
\[
\frac1{a!}\sum_{\sigma\in S_a}
\operatorname{Tr}(\sigma^{-1}\mid S^\lambda)
\prod_{C\text{ a cycle of }\sigma}\psi_{|C|}(R).
\]
The Frobenius character formula identifies this expression with the
specialization of $s_\lambda$. Denote that specialization by
$s_\lambda^\psi(R)$. Thus
\begin{equation}
s_\lambda^\psi(R)=
\chi_t\Hom_{S_a}
 \left(S^\lambda,V_R^{\otimes a}\right),
\label{eq:5.2}
\end{equation}
where $S_a$ acts by graded permutations.
This is an actual finite-dimensional $\sltoo$ representation, so
$s_\lambda^\psi(R)\in\Lef$.

For $R=[r]_t$ with $r$ odd, this is ordinary $S_\lambda(W_r)$.
For $r$ even, all weights are odd and the sign twist changes
$S_\lambda(W_r)$ to $S_{\lambda'}(W_r)$.
Formula \eqref{eq:5.2} also covers direct sums of both parities.
\end{proof}

\begin{corollary}\label{cor:two}
For every $k\geq1$ and $R,S\in\Lef$, replace $p_1(U),p_1(V)$ in
\eqref{eq:1.2} by $R,S$. Every resulting coefficient $P_{a,b;k}(t;R,S)$ belongs
to $\Lef$. All positive $a,b$, including nonprimitive pairs, are allowed.
\end{corollary}
\begin{proof}
For $R,S\in\Lef$, the ring map
\begin{equation}
p_m(U)\longmapsto\psi_m(R),\qquad
p_m(V)\longmapsto\psi_m(S)
\label{eq:5.3}
\end{equation}
fixes $t$ and commutes with all ray Adams operations: indeed
$\psi_n\psi_m(t)=(-1)^{m+1+m(n+1)}t^{mn}
=(-1)^{mn+1}t^{mn}=\psi_{mn}(t)$.
Apply it to the
whole universal factorization. Theorem~\ref{thm:main} gives
\begin{equation}
P_{a,b;k}(t;R,S)=
 \sum_{\lambda,\mu}
 C_{\lambda,\mu;k}(t)
 s_\lambda^\psi(R)s_\mu^\psi(S)\in\Lef
\label{eq:5.4}
\end{equation}
because sums and tensor products preserve finite-dimensional
$\sltoo$ characters.

\end{proof}
For pairing zero the two factors commute. A negative pairing is reduced
to a positive one by exchanging the inputs and the orientation.

\section{Scattering diagrams and theta functions}\label{sec:scattering}
\subsection{The scattering statement}
Let $L$ be a finite-rank free abelian group, put
$L_{\mathbb R}=L\otimes_{\mathbb Z}\mathbb R$, and let
$\omega:L\times L\to\mathbb Q$ be a skew-symmetric bilinear form,
extended to $L_{\mathbb R}$. Let $L_0\subset L$ be a sublattice satisfying $\omega(L_0,L)\subset\mathbb Z$. Choose a
strongly convex rational polyhedral cone $\sigma\subset L_{\mathbb R}$;
write $L^+=(L\cap\sigma)\setminus\{0\}$ and $L_0^+=L_0\cap L^+$.
Choose an integer $D>0$ with $D\omega(L,L)\subset\mathbb Z$. The Weyl monomials
are the basis elements $z^p$, $p\in L$, with
$z^p z^{p'}=t^{\omega(p,p')}z^{p+p'}$ over $\Q(t^{1/D})$.
Choose an integral linear functional strictly positive on
$\sigma\setminus\{0\}$. Complete by its degree, allowing supports
in translates of $\sigma\cap L$. Each bounded-degree slice of this
monoid is finite, so coefficient identities are checked in finite
degree quotients. Different such functionals define the same completion.

For $v\in L_0^+$ not in the radical of $\omega$, put
$v^{\omega\perp}=\{x\in L_{\mathbb R}:\omega(v,x)=0\}$. A wall consists of a rational
polyhedral codimension-one cone $\mathfrak d\subset v^{\omega\perp}$
and an element supported in positive multiples of $v$, such as
$\E(-R(t)z^v)$. The dilogarithm is defined by \eqref{eq:1.1}, with $Z^{md}$
replaced by $z^{mv}$. A wall is incoming if
$x+\mathbb R_{\geq0}v\subset\mathfrak d$ for every $x\in\mathfrak d$;
otherwise it is outgoing. A diagram has finitely many nontrivial walls
at each degree cutoff. At a transverse crossing by a path $\gamma$, its
wall element acts by conjugation, raised to the power
$\operatorname{sign}\omega(v,-\gamma')$. The path-ordered product is
the composition of these actions in traversal order. A diagram is
consistent if every admissible closed path has identity product;
equivalence means equality of path-ordered products. Admissible paths
avoid wall boundaries and intersections of nonparallel walls.
The completion theorem \cite[Theorem 2.13]{DMTheta} supplies the consistent
completion of a finite full-hyperplane incoming diagram by outgoing walls.

\begin{theorem}\label{thm:scattering}
For finitely many $v_i\in L_0^+$ with $\omega(v_i,\cdot)\ne0$ and
$R_i\in\Lef$, the consistent completion of
\[
\{(v_i^{\omega\perp},\E(-R_i(t)z^{v_i})):1\leq i\leq s\}
\]
has a representative all of whose walls have the form
$(\mathfrak d,\E(-R_{\mathfrak d}(t)z^{v_{\mathfrak d}}))$ with
$R_{\mathfrak d}\in\Lef$ and $v_{\mathfrak d}\in L_0^+$.
\end{theorem}
\begin{proof}
Work at a fixed degree cutoff. The change-of-monoid and generic
perturbation construction of \cite[Section 5]{DMTheta} separates incoming
factors and reduces new joints to two-wall problems. Split
$R_i=\sum_r m_{i,r}[r]_t$ into irreducible characters; additivity of the
dilogarithm writes each incoming factor as a product of the corresponding
coincident factors. Each joint has integral pairing because its degrees
lie in $L_0$. Corollary~\ref{cor:two} supplies its outgoing factors with
labels in $\Lef$. This is exactly the sufficient two-wall criterion at
the end of \cite[Section 7.3]{DMTheta}.

The lattice projection in that construction adds the degree labels and
preserves the skew pairing and $t$. Coincident factors may be retained
separately or combined by adding their labels. Both operations preserve
$\Lef$. The construction retains all degrees on a ray, so projection
also retains nonprimitive factors. The compatible degreewise completions
give the asserted diagram by inverse limit. This proves Conjecture 2.17
of \cite{DMTheta}.
\end{proof}

\subsection{Broken-line coefficients}
A broken line ending at a generic point $\mathcal Q\in L_{\mathbb R}$
is a piecewise affine path $\gamma:(-\infty,0]\to L_{\mathbb R}$,
with $\gamma(0)=\mathcal Q$, together with a monomial $c(t)z^m$ on each
linear segment. Its velocity is $-m$. It begins with $z^p$ for a prescribed
$p\in L$ and changes monomial at a wall by selecting a term in the
corresponding conjugation action. It avoids the joints; generic endpoints
are chosen outside the exceptional loci for these paths. The theta
expansion $\vartheta_{p,\mathcal Q}$ is the sum of terminal monomials.
The construction of \cite[Section 3]{DMTheta} makes this sum well-defined
degreewise. Write
\[
\vartheta_{p,\mathcal Q}=z^p+
\sum_{v\in L^+}c_{p,v,\mathcal Q}(t)z^{p+v},
\]
where an absent monomial has coefficient zero; for $p=0$ the theta
function is $1$.

\begin{theorem}\label{thm:theta}
For the incoming data of Theorem~\ref{thm:scattering}, every
$c_{p,v,\mathcal Q}(t)$ belongs to $\Lef$, for all $p\in L$ and all
generic $\mathcal Q$. Consequently Conjectures 3.13 and 1.4 of
Davison--Mandel hold.
\end{theorem}
\begin{proof}
Use the representative from Theorem~\ref{thm:scattering}.
We compute the crossing in the Weyl basis. It suffices first to take
one label $[r]_t$ and an incoming monomial $z^p$. Put
$b=\omega(v,p)\in\mathbb Z$. For $b\ne0$, the crossing sign is
$\varepsilon=\operatorname{sign}b$, since the velocity is $-p$.
Along the ray extend $\psi_m$ by $\psi_m(z^v)=z^{mv}$, and define
$\operatorname{Exp}_\psi(F)=\exp(\sum_{m\geq1}\psi_m(F)/m)$.
Equation \eqref{eq:1.1} reads
$\E(-Pz^v)=\operatorname{Exp}_\psi(Pz^v/(t-t^{-1}))$.
Since $z^v z^p=t^{2b}z^p z^v$, conjugation gives
\[
\E(-\varepsilon[r]_t z^v)z^p\E(-\varepsilon[r]_t z^v)^{-1}
=z^p\operatorname{Exp}_\psi\!\left(
\frac{\varepsilon[r]_t(t^{2b}-1)}{t-t^{-1}}z^v\right)
=z^p\operatorname{Exp}_\psi\!\left([r]_t[|b|]_t t^b z^v\right).
\]
The weights of $W_r\otimes W_{|b|}$ shifted by $b$ all have parity
$r+|b|-2+b\equiv r\pmod2$. The coefficient of $z^{nv}$ in the
last exponential is therefore $t^{nb}$ times the character of
$\Lambda^n(W_r\otimes W_{|b|})$ if $r$ is odd, and of
$\Sym^n(W_r\otimes W_{|b|})$ if $r$ is even. Left multiplication
by $z^p$ contributes $t^{n\omega(p,v)}=t^{-nb}$, canceling the
shift. Thus each resulting Weyl coefficient belongs to $\Lef$.
For $b=0$ the action is the identity. This also proves directly the
special case of \cite[Lemma 3.5]{DMTheta} used here.

For a sum of irreducible labels, compose the commuting same-ray
actions. An existing coefficient in $\Lef$ multiplies these characters;
tensor products and direct sums of $\sltoo$ modules preserve $\Lef$.

Starting with coefficient $1$, induction over bends proves the assertion
for each broken line. At a fixed output degree the defining sum is finite,
so its coefficient is in $\Lef$. This proves Conjecture 3.13.
Here $\mathcal A_{\rm prin}$ is the cluster $\mathcal A$-space with
principal coefficients. The cluster seed diagrams for $\mathcal A$,
$\mathcal A_{\rm prin}$ and
$\mathcal X$ enter this framework by \cite[Lemma 4.3]{DMTheta}; the quantum
$\mathcal A$ case has its standing compatible-pair assumption. In these
diagrams the incoming labels are $1$, and
$\vartheta_{p,\mathcal Q}$ is the expansion of the theta function with
index $p$ in the scattering chart indexed by $\mathcal Q$.
Applying the result to each of these seed lattices proves
Conjecture 1.4 for every index and generic chart.
\end{proof}

\subsection{The ICM 2026 formulation}
Write $x=q^{1/2}$ for the parameter in \cite{DavisonICM}. Its signed
quantum integer is
\[
[\pm r]_q=(-1)^{r+1}\frac{x^r-x^{-r}}{x-x^{-1}}=[r]_{-x}.
\]
Thus evaluation $t=-x$ sends $\Lef$ to nonnegative sums of these
signed integers. This is a translation of parameter conventions.

\begin{corollary}\label{cor:icm}
Conjecture 3.12 of \cite{DavisonICM} holds: for every $n_1,n_2,k\geq1$,
all the ray labels in its ordered factorization are nonnegative sums of
$[\pm r]_q$, $r\geq1$.
\end{corollary}
\begin{proof}
Use the positive-argument Hall identity \eqref{eq:2.5}, specialized to
$R=[n_2]_t$ on the source and $S=[n_1]_t$ on the sink. This is the
sink-before-source order of the ICM statement. With $t=-q^{1/2}$,
its twisted multiplication is the same Euler-form quantum torus
multiplication. Indeed, for $d=(a,b)$ and $e=(c,d_2)$, the Euler
form is $\chi(d,e)=ac+bd_2-kad_2$, so
$-(\chi(d,e)-\chi(e,d))=k(ad_2-bc)$, the exponent in our torus.
This is the convention of \cite[Section 3.3]{DavisonICM}. The plethystic operation also agrees. Under $t=-x$ the Adams
operation becomes ordinary substitution $x\mapsto x^m$, and
\[
\left.\log\E(P(t)Z^d)\right|_{t=-x}
=\sum_{m\geq1}\frac{P(-x^m)}{m(x^m-x^{-m})}Z^{md}.
\]
This is $\log\operatorname{Exp}(P(-x)Z^d/(x-x^{-1}))$, where
$\operatorname{Exp}(F)=\exp(\sum_{m\geq1}\Psi_m(F)/m)$,
with $\Psi_m(x)=x^m$ and $\Psi_m(Z^d)=Z^{md}$, is ordinary
plethystic exponentiation on this ray. Since
$1/(x-x^{-1})=-q^{1/2}/(1-q)$, it is the dilogarithm in
\cite[Example 3.2]{DavisonICM}.
Consequently the ordered factors in the two
identities agree by uniqueness, including every multiple on each ray.
Corollary~\ref{cor:two} and $[r]_{-x}=[\pm r]_q$ give the result. More explicitly, for
positive source and sink degrees $a,b$, its coefficient is
$P_{a,b;k}(-x;[n_2]_{-x},[n_1]_{-x})$; the axis coefficients are the
two prescribed inputs.
\end{proof}

\section{Colored BPS invariants of acyclic quivers}\label{sec:acyclic}
\subsection{The multialphabet formula}
The two-sided construction extends to one alphabet at each vertex.
It gives Schur--Lefschetz positivity in all alphabets simultaneously.

Let $Q$ be a finite acyclic quiver with vertex set $Q_0$ and arrow
set $Q_1$, allowing multiple arrows. For $d,e\in\mathbb N^{Q_0}$ put
\[
A(d,e)=\sum_{a:i\to j}d_i e_j,\qquad
\chi_Q(d,e)=\sum_i d_i e_i-A(d,e).
\]
For a real weight $\zeta=(\zeta_i)$ define
$|d|=\sum_i d_i$ and $\mu(d)=\zeta\cdot d/|d|$ for $d\ne0$.
A nonzero representation is semistable when every nonzero
subrepresentation has slope at most its slope, and stable when the
inequality is strict for every proper nonzero subrepresentation. Fix a value $\mu$ for which the stability is
$\mu$-generic:
$\chi_Q(d,e)=\chi_Q(e,d)$ for dimensions on that slope.
Replace vertex $i$ by $r_i\geq1$ colors; replace every arrow
by all pairs between its colored endpoints. A colored dimension vector
is an array $\alpha=(\alpha_{i,c})$, with $i\in Q_0$,
$1\leq c\leq r_i$ and $\alpha_{i,c}\in\mathbb N$. Write $\pi(\alpha)_i=
\sum_c\alpha_{i,c}$ and let $b_\alpha(t)$ be the normalized
zero-potential BPS character for the inherited slope stability. Explicitly,
this is the character of the intersection cohomology of the stable
closure shifted by $A(d,d)-\sum_{i,c}\alpha_{i,c}^2+1$, for
$d=\pi(\alpha)$, and zero when the stable locus is empty.
Each vertex has the even alphabet $U_i=(u_{i,1},\ldots,u_{i,r_i})$;
$\mathbf u^\alpha=\prod_{i,c}u_{i,c}^{\alpha_{i,c}}$.
Put $G_d=\prod_i S_{d_i}$. For a graded $G_d$ representation $R$, define its multialphabet Frobenius
characteristic by
\[
\ch_{G_d}(R)=\sum_{\lambda_i\vdash d_i}
\chi_t\Hom_{G_d}(\boxtimes_i S^{\lambda_i},R)
\prod_i s_{\lambda_i}(U_i).
\]
For $d_i=0$, the group and its representation are trivial and the empty
partition contributes $1$.

For nonzero $d$ on the slope let $Q^d$ have $d_i$ one-dimensional clones at
vertex $i$, with all arrow pairs. Put $\epsilon_d=\boxtimes_i\sgn_{d_i}$. Give the clones at $i$ the weight inherited from $\zeta_i$.
Let $N_d$ denote its semistable coarse moduli and $N_d^{\rm st}$ its
stable open locus. Define
\[
I_d=\begin{cases}
\IH(N_d)[A(d,d)-|d|+1],&N_d^{\rm st}\ne\varnothing,\\
0,&N_d^{\rm st}=\varnothing,
\end{cases}
\]
where the shift in the first branch is the dimension of $N_d$.

\begin{theorem}\label{thm:acyclic}
For every $\mu$-generic slope and every nonzero $d$ on it,
\begin{equation}
\sum_{\pi(\alpha)=d}b_\alpha(t)\mathbf u^\alpha
=\ch_{G_d}(\epsilon_d\otimes I_d).
\label{eq:A.1}
\end{equation}
The right-hand side is evaluated in the same finite alphabets as the left.
Equivalently, its universal coefficient of $\prod_i s_{\lambda_i}(U_i)$ is
\begin{equation}
\chi_t\Hom_{G_d}\!\left(\boxtimes_iS^{\lambda_i},
\epsilon_d\otimes I_d\right)\in\Lef.
\label{eq:A.2}
\end{equation}
The group $G_d$ permutes clones within each fixed original vertex.
\end{theorem}

\begin{proof}
We extend the constructions of Sections~\ref{sec:polarization}--\ref{sec:lefschetz}. All colored and thin quivers inherit $\mu$-genericity:
the antisymmetrized Euler form depends only on projected dimensions.
At fixed $d$, only finitely many subdimensions matter. One can choose
an integral King weight $\theta$ preserving their slope comparisons
and equalities. Indeed, the conditions for equality are homogeneous
linear equations with integer coefficients in the weight vector.
Their solution space has a rational basis. The finitely many strict
inequalities cut out an open subset of this space containing
$(\zeta_i-\mu)_i$. Choose a rational point in it and clear positive
denominators. This also gives $\theta(d)=0$. 

Give every original vertex $i$ an auxiliary endomorphism, an invariant
full flag and $f\geq1$ framing vectors from a common one-dimensional vertex.
Choose rational $0<\epsilon<1$. Use
$\theta_i-\epsilon/|d|$ and $\theta_\infty=\epsilon$.
For a subobject of original dimension $e\leq d$ and framing dimension
$\eta\in\{0,1\}$, its weight is
$\sum_i\theta_i e_i+\epsilon(\eta-|e|/|d|)$.
Its integer part and perturbation vanish simultaneously only when
$e=0,\eta=0$ or $e=d,\eta=1$. Thus stable equals semistable.
The effective gauge action is free.

Choose positive topological heights $w_j>w_i$ along every arrow.
The central one-parameter subgroup with weights $w_i$ gives all
original arrows and framing variables nonzero weights of the same
sign, and all auxiliary loops weight zero. The invariant ring
therefore contains only the independent loop characteristic
polynomials. This proves that the affine GIT base is
$\prod_i\Sym^{d_i}\mathbb A^1$. The all-flag ordered-spectrum map
to $\prod_i\mathbb A^{d_i}$ is proper by relative GIT and the closed
graph argument, and smooth by its free Borel presentation. Its
relative dimension is
\[
A(d,d)+(f-1)|d|.
\]
Regular eigenline decomposition and finite-pushforward IC uniqueness
identify its Springer action with the geometric $G_d$ action exactly
as before.

For the colored composition $\alpha$, the block sign projector has
shift $\sum_{i,c}\alpha_{i,c}(\alpha_{i,c}-1)$. The centers are
\[
\delta_{\rm thin}=A(d,d)-|d|,
\quad
\delta_\alpha=A(d,d)-\sum_{i,c}\alpha_{i,c}^2,
\]
whose difference is that shift. Framing at every vertex
ensures that a bad frame for a proper equal-slope subobject $e$
has codimension at least
$f(|d|-|e|)-\sum_{i,c}\lfloor\alpha_{i,c}^2/4\rfloor$.
Here $H_\alpha$ is the cohomology of the colored semistable stack
shifted by $\delta_\alpha$, and $H_{{\rm thin},d}$ is the thin
semistable stack cohomology shifted by $\delta_{\rm thin}$.
Ordinary-degree stabilization therefore proves
\begin{equation}
[H_\alpha]=[(\epsilon_d\otimes H_{{\rm thin},d})^{G_\alpha}],
\quad G_\alpha=\prod_{i,c}S_{\alpha_{i,c}}.
\label{eq:A.3}
\end{equation}

If the thin stable locus is empty, all colored stable loci are empty:
otherwise choose bases in a stable colored representation and expand
its matrices into thin arrows. Every thin subobject would be a
colored coordinate-subspace subobject, so the thin object is stable.
In this branch both sides of \eqref{eq:A.1} are zero by the definition of BPS.
When the stable locus is nonempty it is dense, since the representation
space is irreducible; the canonical primitive action is then the
geometric action on $I_d$, as in the main proof.

For two disjoint thin blocks of projected sizes $d,e$, their Euler
pairing is $-A(d,e)$. The self-pairing of the first block is
$|d|-A(d,d)$, which is congruent to $\chi_Q(d,d)$ modulo two
because $d_i^2\equiv d_i$. Substituting these expressions into
\eqref{eq:4.1} and adding the clone-sign exponent $\sum_i d_i e_i$
gives the residual exchange form
\begin{equation}
\rho(d,e)=\chi_Q(d,e)+\chi_Q(d,d)\chi_Q(e,e)\pmod2.
\label{eq:A.4}
\end{equation}
For this calculation put $q_Q(d)=\chi_Q(d,d)\bmod2$. On the mod-two span of the same-slope lattice,
$\mu$-genericity gives
$q_Q(d+e)=q_Q(d)+q_Q(e)+\chi_Q(d,e)+\chi_Q(e,d)
=q_Q(d)+q_Q(e)$. Hence $\rho$ is symmetric bilinear, and
$\rho(d,d)=q_Q(d)+q_Q(d)^2=0$.
Choose a basis of this $\mathbb F_2$ vector space. Define $\psi$ to
equal $\rho$ on ordered pairs of basis vectors above the diagonal,
and zero on and below the diagonal, extending bilinearly. Then
$\psi+\psi^{\mathsf T}=\rho$. On an ordered support partition with
projected block sizes $d_1,\ldots,d_r$, multiply by
\begin{equation}
(-1)^{\sum_{a<b}\psi(d_a,d_b)}.
\label{eq:A.5}
\end{equation}
Under an adjacent block exchange its scalar changes by
$(-1)^{\rho(d_a,d_{a+1})}$. Thus this scalar conjugation takes the residual twisted
factor permutations to ordinary graded permutations. Every external
clone permutation preserves each ordered block's projected size, so
the conjugation commutes with $G_d$. It therefore also commutes with Young
invariants and color evaluation. In tensor length one the scalar is $1$;
it introduces no sign on the primitive or its geometric action.
This is the explicit equivariant underlying-object version of
\cite[Proposition 6.2]{DMCoHA}, with the choice made on original
dimensions rather than on clone labels. On a single ray, writing $d=nu$ and $e=mu$ gives
$\rho(d,e)=nm(q_Q(u)+q_Q(u)^2)=0$.

The relative Hall maps are also compatible with clone permutations:
for disjoint supports $d,e$, the extension bundle has rank $A(e,d)$
and the coordinate-zero embedding has codimension $A(d,e)$.
Genericity gives $A(d,e)=A(e,d)$, and the shift difference is their
sum, exactly the Gysin degree. The primitive inclusion is natural as
in Lemma~\ref{lem:pbw}. Relative PBW followed by \eqref{eq:A.5}, ordinary color evaluation, and \eqref{eq:A.3}
now gives the same character series as colored integrality. Induction
on $|d|$, subtraction of lower products, and cancellation of
$t/(1-t^2)$ identify each primitive, proving \eqref{eq:A.1}. The thin moduli is
projective toric because $Q$ is acyclic. A $G_d$-invariant ample class
gives Hard Lefschetz on every multiplicity space, proving \eqref{eq:A.2}.
\end{proof}

\begin{remark}
For one isolated original vertex and $d=2$, all colored degree-two
BPS vanish, while the thin semistable coarse moduli is a point.
Using the entire semistable IH without the empty-stable rule would
incorrectly yield $s_{(1,1)}(U)$. \end{remark}

For example, take the chain $1\to2\to3$ with weights $(1,0,-1)$.
The slope-zero vectors are $(x,y,x)$, and their Euler pairing is
$2xu+yv-xv-yu$ on $(x,y,x),(u,v,u)$, so this slope is $\mu$-generic.
For $d=(1,2,1)$, the thin quiver has two length-two paths between its
endpoints. Write the arrows on the two paths as $a_1,b_1$ and
$a_2,b_2$. The weight-zero condition at each middle clone forces
a semi-invariant monomial to contain equal exponents of $a_i$ and
$b_i$. Its degree is the sum of these two exponents. Consequently
the graded semi-invariant ring is $\C[a_1b_1,a_2b_2]$, with both
generators in degree one. Its projective spectrum is
$N_d\cong\mathbb P^1$. The middle $S_2$ exchanges
these coordinates and acts trivially on cohomology. Hence
\[
\sum_{\pi(\alpha)=(1,2,1)}b_\alpha(t)\mathbf u^\alpha
=[2]_t\,s_{(1)}(U_1)s_{(1,1)}(U_2)s_{(1)}(U_3).
\]
In particular, distinct middle colors contribute a nonzero Lefschetz
character, whereas one middle color gives zero. The latter also follows
directly: a map from a two-dimensional middle space to the last vertex
has a nonzero kernel, which, supported only at the middle vertex, is a slope-zero proper subrepresentation.

\subsection{A cyclic zero-potential example}
\begin{remark}
For the two-cycle $1\xrightarrow{a}2\xrightarrow{b}1$, take dimension
$(1,1)$, zero potential and King weight $(1,-1)$. Stability is equivalent
to $a\ne0$: when $a=0$ the first vertex is a positive-weight subobject,
whereas with $a\ne0$ the only possible proper subobject is supported at
the second vertex. Gauge fixing $a=1$ leaves $b\in\mathbb A^1$ free.
The stable moduli is therefore $\mathbb A^1$, whose centered ordinary
cohomology has character $t^{-1}$, outside $\Lef$. This nonprojective moduli space therefore fails the Lefschetz conclusion
of Theorem~\ref{thm:acyclic}. Its degree is central, so its adjoint
action on the coefficient-free quantum torus is the identity.
\end{remark}

\medskip
\begingroup\small
\noindent\textsc{Zhili College, Tsinghua University, Beijing 100084, China}\par
\noindent\textit{Email address:}\enspace
\mbox{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}}\par
\endgroup
\end{document}